\documentclass[11pt]{amsart}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{fact}[proposition]{Fact}
\newtheorem{certificate}[proposition]{Certificate}
\theoremstyle{remark}
\newtheorem{remark}[proposition]{Remark}

\numberwithin{equation}{section}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\lc}{\operatorname{lc}}
\newcommand{\file}[1]{{\def\_{\textunderscore\allowbreak}\texttt{#1}}}
\newcommand{\repourl}{\url{https://github.com/telaviv/padic-log-products}}

\begin{document}

\hypersetup{pdftitle={Products of two p-adic logarithms at prime powers},pdfauthor={Shawn Krisman}}
\title[Products of two $p$-adic logarithms]{Products of two $p$-adic logarithms at prime powers}

\author{Shawn Krisman}


\begin{abstract}
Let $p$ be a prime, $k\ge1$ and $x=p^k$. We prove that the $p$-adic number
$\theta_p(x)=\log_p(1+x)\log_p(1-x)$ is irrational whenever $x\ge79$; for instance $\log_3(82)\log_3(-80)$,
$\log_2(129)\log_2(-127)$ and $\log_{79}(80)\log_{79}(-78)$ are irrational. A recent theorem of Kawashima on
polylogarithms at algebraic points implies the irrationality of $\theta_p(p^k)$, together with much more, when
$p^k>4.5\cdot10^{11}$; the content of the present note is the explicit range, which contains all the small natural
members. The proof reads Lysov's Hermite--Pad\'e forms for $\log(1+1/z)\log(1-1/z)$ $p$-adically: the remainders are
$p$-adically small by their contact order, a content lemma removes the primes $p'$ with $\{n/p'\}\ge\frac34$ from the
denominators, the archimedean growth is controlled by the characteristic roots of the order-four recurrence satisfied
by Lysov's forms, and nonvanishing follows by running the recurrence backwards to $\theta_p(x)\ne0$. The proof uses the
prime number theorem and two small rigorous computer certificates.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

For a prime $p$ let $\log_p$ be the $p$-adic logarithm, $\log_p(1+u)=\sum_{m\ge1}(-1)^{m+1}u^m/m$ for $u\in p\ZZ_p$.

\begin{theorem}\label{thm:main}
Let $p$ be a prime, $k\ge1$ an integer and $x=p^k$. If $x\ge79$, then
\[
\theta_p(x):=\log_p(1+x)\,\log_p(1-x)\notin\QQ .
\]
\end{theorem}

Since $\theta_p(-x)=\theta_p(x)$, the same holds for $x=-p^k$. The prime powers covered are every prime $p\ge79$ (with
$k=1$) and $3^4=81$, $11^2=121$, $5^3=125$, $2^7=128$, $13^2=169$, $3^5=243$, $2^8=256$, $17^2=289$, $7^3=343$, and so on;
the excluded prime powers are those below $79$. For $79\le x\le98$ the proof uses a content lemma
(Lemma~\ref{lem:content}); without it the same argument gives $x\ge99$ (Remark~\ref{rem:nocontent}).

\subsection{Prior work and what is new}\label{sec:prior}
\emph{Archimedean products.} Hata \cite{Hat98} proved that $1,\log(1+1/q),\log(1-1/q)$ and $\log(1+1/q)\log(1-1/q)$ are
linearly independent over $\QQ$ for integers $q\ge54$. Lysov \cite{Lys17,Lys18} found explicit type~II Hermite--Pad\'e
approximants for $(\log(1+1/z),\log(1-1/z),\log(1+1/z)\log(1-1/z))$ and proved $\log(1+1/q)\log(1-1/q)\notin\QQ$ for
$q\ge33$. In \cite{Kri26} we lowered this to $q\ge22$, assuming the holonomy bound \cite[Thm.~7.0.1]{CDT} of
Calegari, Dimitrov and Tang (an unrefereed preprint); the present note is the $p$-adic counterpart, and it uses Lysov's forms in the normalisation and with the
lemmas of \cite[\S3]{Kri26}.

\emph{$p$-adic values.} Kawashima \cite[Cor.~2.3]{Kaw26} gives, for a number field $K$, a place $v_0$, pairwise
distinct $\alpha_1,\dots,\alpha_m\in K^\times$, $\beta\in K$ with $|\beta|_{v_0}>H_{v_0}(\alpha)$ and an integer $r$, the
linear independence over $K$ of $1$ and the products $\mathrm{Li}_{s_1}(\alpha_{i_1}/\beta)\cdots
\mathrm{Li}_{s_k}(\alpha_{i_k}/\beta)$ with $|s|\le r$, provided a quantity $V_{v_0}(\alpha,\beta)$ is positive. With
$K=\QQ$, $v_0=p$, $m=r=2$ (so $M=(m+1)^r-1=8$), $\alpha=(1,-1)$ and $\beta=p^{-k}$ one finds
$V_p=k\log p-(8\log2+3\log3+18)$. Hence the numbers $1$, $\log_p(1\pm x)$, $\mathrm{Li}_2(\pm x)$, $\log_p(1\pm x)^2$,
$\theta_p(x)$ are $\QQ$-linearly independent, and in particular $\theta_p(x)\notin\QQ$, as soon as
$x=p^k>e^{26.84}\approx4.5\cdot10^{11}$. (This specialisation is ours; \cite{Kaw26} states no $p$-adic example. As far as we
know \cite{Kaw26} is unrefereed.) Theorem~\ref{thm:main} is the explicit range below this bound. The general theorems on
$p$-adic values of $G$-functions (Bombieri \cite{Bom81}, V\"a\"an\"anen and Xu \cite{VX89}) give lower bounds for
polynomials in the values at points $\xi$ with $|\xi|_v<e^{-c\lambda(\log h)^{(4n-1)/4n}(\log\log h)^{1/4n}}$, $h(\xi)\le h$
\cite[Theorem, condition (3)]{VX89}, with constants depending on the system. For $\xi=p^k$ this size condition holds once
$p^k$ is large enough, but the resulting bound is not explicit, and we have not checked whether the hypotheses of
\cite{VX89} (a homogeneous system with algebraically independent solutions) cover $\log(1\pm z)$. In any case the large
$x$ are covered by \cite{Kaw26}.

\emph{Products of $p$-adic logarithms.} In \cite{Kri26p} we proved that $\log_p2\cdot\log_p(3+\sqrt2)$ is not a
$p$-adic linear form in logarithms of algebraic numbers, hence irrational, for every prime $p\equiv\pm3\pmod8$. That
argument transposes Diaz's complex-conjugation trick to a local Galois element and needs an argument moved by
$\mathrm{Gal}(\overline{\QQ}_p/\QQ_p)$; it says nothing about products of logarithms of rational numbers. Apart from
\cite{Kaw26} (and possibly results of the type of \cite{VX89} for large $x$), we found no irrationality result for a
product of two $p$-adic logarithms of rational numbers.

\subsection{Method and status}
For $n\ge0$ let $Q_n$ be Lysov's even polynomial of degree $6n$ and $P_{3,n}$ the polynomial part of $Q_n(z)\log(1+1/z)
\log(1-1/z)$ at $z=\infty$. The remainder $Q_n f_3-P_{3,n}$ vanishes to order $2n+1$ at $z=\infty$. At $z=1/x$ this
expansion converges $p$-adically, and the integers
\[
N_n=\frac{T_n}{d_n}\,x^{6n}\bigl(a\,Q_n(1/x)-b\,P_{3,n}(1/x)\bigr)\qquad(\theta_p(x)=a/b)
\]
are $p$-adically of size $x^{-8n}$, while their archimedean size is $x^{6n}$ times the denominators $T_n/d_n$ times
the growth of the recurrence of Lysov's forms \cite[Prop.~3.4]{Kri26} at $w=x^{-2}$. The product formula gives the theorem once
\[
M(x):=6-\Bigl(3\log2-\frac\pi2\Bigr)+\log\rho(x^{-2})-2\log x<0,
\]
where $\rho(w)$ is the largest modulus of a root of the characteristic quartic of that recurrence at $w$
(Proposition~\ref{prop:budget}); this holds exactly for integers $x\ge79$ (Certificate~\ref{cert:rho}). Nonvanishing of
$N_n$ for infinitely many $n$ comes from the recurrence run backwards (Lemma~\ref{lem:nonvanishing}).

The external inputs are: the prime number theorem; Lysov's contact orders, the denominator bound and the order-four
recurrence, proved in \cite[Lemmas~3.1, 3.3, Prop.~3.4]{Kri26} (the recurrence by exact creative-telescoping certificates);
and two rigorous computations (Certificates~\ref{cert:rho} and~\ref{cert:p0}), whose scripts are in the folder
\file{certificates/} of the repository \repourl{}. The proof was checked by an adversarial AI referee, and this note by a second one
(Section~\ref{sec:provenance}); neither replaces a human expert's reading, and nothing is formalised.

\section{Lysov's forms}\label{sec:forms}

For integers $n\ge0$ and $l$ put
\[
c_{n,l}=\sum_k(-1)^{n+l}\binom{n+l}{l}\binom{n}{l-k}\binom{2n+k}{2k}\binom{n+k}{k}\binom{4n+2k}{2n+k}
\]
(sum over $0\le k\le2n$ with $0\le l-k\le n$), $Q_n(z)=\sum_{l=0}^{3n}c_{n,l}z^{2l}\in\ZZ[z]$, and
$f_3(z)=\log(1+1/z)\log(1-1/z)=\sum_{M\ge1}t_{2M}z^{-2M}$ with
\[
t_{2M}=-\frac{A_{2M-1}}{M},\qquad A_N=\sum_{i=1}^N\frac{(-1)^{i+1}}i
\]
\cite[(3.1)]{Kri26}. Let $P_{3,n}$ be the polynomial part of $Q_nf_3$ (a polynomial in $z^2$ of degree $\le6n-2$ in $z$) and
$R_{3,n}=Q_nf_3-P_{3,n}=\sum_{m\ge1}r_{2m}z^{-2m}$, so $r_{2m}=\sum_lc_{n,l}t_{2l+2m}$. Put $T_n=\lcm(1,\dots,4n)\cdot
\lcm(1,\dots,2n)$ and $d_n=\prod\{q\text{ prime}:\{n/q\}\ge\frac34\}$; every prime of $d_n$ is $\le\frac43n$, so $d_n\mid T_n$.

\begin{fact}[{\cite[Lemma~3.1]{Kri26}}, after {\cite[Lemmas~7, 8]{Lys18}}]\label{fact:contact}
$R_{3,n}(z)=O(z^{-2n-1})$ as $z\to\infty$; that is, $r_{2m}=0$ for $1\le m\le n$.
\end{fact}

\begin{fact}[{\cite[Lemma~3.3]{Kri26}}]\label{fact:den}
$T_nP_{3,n}\in\ZZ[z]$.
\end{fact}

\begin{fact}[{\cite[Prop.~3.4]{Kri26}}]\label{fact:rec}
There are $p_0,\dots,p_4\in\ZZ[n,w]$, each of degree $34$ in $n$, such that for every integer $n\ge0$ and every
$z\in\CC$, with $w=z^2$, $\sum_{i=0}^4p_i(n,z^2)X_{n+i}(z)=0$ for $X\in\{Q,P_3\}$. Their leading coefficients in $n$
satisfy $\sum_{j=0}^4\lc_n(p_j)(w)\lambda^j=2^{59}(8w+1)(9w-1)(25w-16)\,\chi_w(-\lambda)$, where
\[
\begin{aligned}
\chi_w(\lambda)={}&\lambda^4+(16384w^3-20480w^2+5248w-64)\,\lambda^3\\
&+(135168w^2+159744w+1536)\,\lambda^2\\
&+(294912w-16384)\,\lambda+65536 .
\end{aligned}
\]
\end{fact}

In particular $\lc_n(p_4)(w)=2^{59}(8w+1)(9w-1)(25w-16)$. We write $\rho(w)$ for the largest modulus of a root of
$\chi_w$. The explicit $p_i$ are in \file{certificates/i1\_L4\_symbolic.json} accompanying this note (identical to the
file of that name in the code of \cite{Kri26}).

\begin{lemma}[content]\label{lem:content}
For every $n\ge1$: $d_n\mid c_{n,l}$ for all $l$, and $T_nP_{3,n}\in d_n\ZZ[z]$.
\end{lemma}

The first assertion is \cite[Lemma~9]{Lys18}; we give the proof, which combines it with the proof of
Fact~\ref{fact:den}.

\begin{proof}
Fix a prime $q$ with $\eta:=\{n/q\}\ge\frac34$; then $q\le\frac43n$. We use Kummer's theorem: $v_q\binom AB$ is the
number of indices $i\ge1$ with $\lfloor A/q^i\rfloor-\lfloor B/q^i\rfloor-\lfloor(A-B)/q^i\rfloor=1$ (each such
difference is $0$ or $1$). Consider a nonzero summand of $c_{n,l}$, indexed by $k$, and put $\xi=\{k/q\}$.

\emph{Level one.} If $\eta+\xi\ge1$, then the level-one difference for $\binom{n+k}{k}$ is $1$. Otherwise $\xi<\frac14$,
so $2\eta+\xi\in[\frac32,2)$ and $\{(2n+k)/q\}=\{2\eta+\xi\}\ge\frac12$, whence
$\lfloor(4n+2k)/q\rfloor-2\lfloor(2n+k)/q\rfloor=1$: the level-one difference for $\binom{4n+2k}{2n+k}$ is $1$. In either
case the summand has $v_q\ge1$, so $q\mid c_{n,l}$. This proves $d_n\mid c_{n,l}$.

\emph{$P_3$.} By definition $P_{3,n}(z)=\sum_lc_{n,l}\sum_{m=1}^{l}t_{2m}z^{2(l-m)}$, so it suffices to show that each
$T_nc_{n,l}A_{2m-1}/m$ with $1\le m\le l\le3n$ has $v_q\ge1$. We have $v_q(A_{2m-1})\ge-e_2$ and $v_q(1/m)=-e_1$ with
$e_1=v_q(m)$, $e_2=\lfloor\log_q(2m-1)\rfloor$, and $v_q(T_n)=\lfloor\log_q4n\rfloor+\lfloor\log_q2n\rfloor$. As in
\cite[proof of Lemma~3.3]{Kri26}:
\begin{itemize}
\item $e_1\le\lfloor\log_q2n\rfloor+\delta_1$, where $\delta_1=1$ if $q^a\mid m$ for some $q^a\in(2n,3n]$ and
$\delta_1=0$ otherwise (since $m\le3n<2\cdot2n$ at most one such power can occur beyond $2n$);
\item $e_2\le\lfloor\log_q4n\rfloor+\delta_2$, where $\delta_2=1$ if some $q^b\in(4n,2m-1]$ and $\delta_2=0$ otherwise
(since $2m-1<6n<2\cdot4n$).
\end{itemize}
If $\delta_1=1$, then for every nonzero summand $n<q^a$, $k\le2n<q^a$ and $n+k\ge l\ge m\ge q^a$, so the level-$a$
difference for $\binom{n+k}{k}$ is $1$. If $\delta_2=1$, then $2n+k\le4n<q^b<2m\le2l\le2n+2k$ and $4n+2k\le8n<2q^b$, so
the level-$b$ difference for $\binom{4n+2k}{2n+k}$ is $1$. Since $q\le\frac43n<2n$, these levels satisfy $a,b\ge2$, so
they are different from the level-one carry found above. Kummer's count adds over levels and over the binomial factors,
so every nonzero summand, hence $c_{n,l}$, has $v_q\ge1+\delta_1+\delta_2$. Therefore
\[
\begin{aligned}
v_q\bigl(T_nc_{n,l}A_{2m-1}/m\bigr)\ge{}&\lfloor\log_q4n\rfloor+\lfloor\log_q2n\rfloor+1+\delta_1+\delta_2\\
&-\bigl(\lfloor\log_q2n\rfloor+\delta_1\bigr)-\bigl(\lfloor\log_q4n\rfloor+\delta_2\bigr)\\
={}&1 .
\end{aligned}
\]
Together with Fact~\ref{fact:den} for the primes not dividing $d_n$, this gives $T_nP_{3,n}\in d_n\ZZ[z]$.
\end{proof}

Exact checks of Lemma~\ref{lem:content} for every $1\le n\le300$ (the script \file{content\_check.py} of our earlier
pilot) and, independently, for $n=4,8,\dots,64$, find no failure.

\section{The \texorpdfstring{$p$}{p}-adic remainder}\label{sec:padic}

Fix a prime $p$, $k\ge1$ and $x=p^k$.

\begin{lemma}\label{lem:padic}
For every $n\ge0$ the series $E_n:=\sum_{m>n}r_{2m}x^{2m}$ converges in $\QQ_p$,
\[
E_n=Q_n(1/x)\,\theta_p(x)-P_{3,n}(1/x),
\]
and $v_p(E_n)\ge(2n+2)k-2\log_p(8n+2)$.
\end{lemma}

\begin{proof}
For $|u|_p<1$ the two logarithm series converge, and their Cauchy product converges to
$\log_p(1+u)\log_p(1-u)=\sum_Mt_{2M}u^{2M}$ (its coefficients are those of the formal product). Since $v_q(A_N)\ge
-\lfloor\log_qN\rfloor$ for every prime $q$, we have
\[
v_p(t_{2M})\ge-v_p(M)-\lfloor\log_p(2M-1)\rfloor\ge-2\log_p(2M).
\]
The identity $Q_n(z)f_3(z)-P_{3,n}(z)=R_{3,n}(z)$ holds in $\QQ((1/z))$ (a Laurent polynomial times a power series in
$1/z$). Substituting $1/z=x$ term by term is legitimate in $\QQ_p$ because every series involved converges: the terms of
$R_{3,n}(1/x)$ have $v_p(r_{2m}x^{2m})\ge2mk-2\log_p(6n+2m)\to\infty$, using $c_{n,l}\in\ZZ$ and $l\le3n$. By
Fact~\ref{fact:contact}, $r_{2m}=0$ for $m\le n$. For $m\ge n+1$ the bound $2mk-2\log_p(6n+2m)$ increases with $m$ (its
increment is $2k-2\log_p\frac{6n+2m+2}{6n+2m}\ge0$), so its minimum is at $m=n+1$, and the ultrametric inequality gives the
claim.
\end{proof}

\section{Archimedean growth}\label{sec:growth}

\begin{lemma}\label{lem:perron}
Let $w\in\CC$ with $(8w+1)(9w-1)(25w-16)\ne0$. Then every solution $(u_n)$ of $\sum_{i=0}^4p_i(n,w)u_{n+i}=0$
($n\ge0$) satisfies $\limsup_n|u_n|^{1/n}\le\rho(w)$.
\end{lemma}

\begin{proof}
Since every $p_i$ has degree $34$ in $n$ and $\lc_n(p_4)(w)\ne0$, there is $n_1$ with $p_4(n,w)\ne0$ for $n\ge n_1$,
and $p_i(n,w)/p_4(n,w)\to a_i:=\lc_n(p_i)(w)/\lc_n(p_4)(w)$. By Fact~\ref{fact:rec}, $\sum_ia_i\lambda^i$ is a nonzero
multiple of $\chi_w(-\lambda)$, so its roots have largest modulus $\rho(w)$. With $U_n=(u_n,\dots,u_{n+3})^T$ we have
$U_{n+1}=C_nU_n$ for $n\ge n_1$, where the companion matrices $C_n$ converge to the companion matrix $C$ of
$\sum_ia_i\lambda^i$, whose spectral radius is $\rho(w)$. For $\varepsilon>0$ choose a vector norm whose operator norm
satisfies $\|C\|\le\rho(w)+\varepsilon$ (from a Jordan basis with rescaled vectors). Then $\|C_n\|\le\rho(w)+2\varepsilon$
for $n\ge n_2$, hence $\|U_n\|\le K(\rho(w)+2\varepsilon)^n$.
\end{proof}

By Fact~\ref{fact:rec}, $u_n=Q_n(1/x)$ and $u_n=P_{3,n}(1/x)$ are such solutions with $w=x^{-2}$, and
$(8w+1)(9w-1)(25w-16)\ne0$ at $w=x^{-2}$ for every integer $x\ge4$.

\section{Nonvanishing}\label{sec:nonvanishing}

\begin{certificate}\label{cert:p0}
$p_0(n,w)\ne0$ for every integer $n\ge0$ and every real $w\in(0,79^{-2}]$.
\end{certificate}

\emph{Verification} (\file{cert\_p0.py}, exact). Write $p_0(n,w)=\sum_{a\le34,\,b\le3}c_{a,b}n^aw^b$. Put
$W_0=79^{-2}$, $\ell_b=c_{34,b}$ and $S_a=\sum_b|c_{a,b}|W_0^b$. One checks in exact rational arithmetic that
$L:=|\ell_0|-\sum_{b\ge1}|\ell_b|W_0^b>0$ and $L>\sum_{a<34}S_a/100^{34-a}$; hence $|p_0(n,w)|\ge n^{34}L-\sum_{a<34}
n^aS_a>0$ for all $n\ge100$ and $w\in[0,W_0]$ (each $n^{a-34}$ decreases in $n$). For $0\le n<100$, the polynomial
$p_0(n,\cdot)\in\ZZ[w]$, of degree $\le3$, has no real root in $(0,W_0]$; this is checked by certified root isolation
(FLINT/Arb \cite{FLINT,Arb}).

\begin{lemma}\label{lem:nonvanishing}
Let $x=p^k\ge79$. For every $m\ge1$, at least one of $E_m,E_{m+1},E_{m+2},E_{m+3}$ is nonzero.
\end{lemma}

\begin{proof}
By Fact~\ref{fact:rec} at $z=1/x$ and Lemma~\ref{lem:padic}, $E_n=Q_n(1/x)\theta_p(x)-P_{3,n}(1/x)$ is a
$\QQ_p$-combination with constant coefficients of two solutions of the recurrence with $w=x^{-2}$, so it is a solution
for all $n\ge0$. Suppose $E_m=\dots=E_{m+3}=0$. For $n=m-1,m-2,\dots,0$ the recurrence gives $p_0(n,w)E_n=
-\sum_{i=1}^4p_i(n,w)E_{n+i}=0$, and $p_0(n,x^{-2})\ne0$ by Certificate~\ref{cert:p0}; hence $E_0=0$. But $Q_0=1$ and
$P_{3,0}=0$ (since $f_3=O(z^{-2})$), so $E_0=\theta_p(x)$. Finally $\theta_p(x)\ne0$: the kernel of $\log_p$ on
$1+p\ZZ_p$ consists of roots of unity (\cite[Ch.~5]{Rob00}), the only roots of unity in $\QQ$ are $\pm1$, and
$1+x\ge80$, $1-x\le-78$.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\begin{proposition}\label{prop:budget}
Let $x=p^k$ with $(8w+1)(9w-1)(25w-16)\ne0$ at $w=x^{-2}$, and suppose
\[
M(x):=6-\Bigl(3\log2-\frac\pi2\Bigr)+\log\rho(x^{-2})-2\log x<0 .
\]
If moreover the conclusion of Lemma~\ref{lem:nonvanishing} holds at $x$, then $\theta_p(x)\notin\QQ$.
\end{proposition}

\begin{proof}
Suppose $\theta_p(x)=a/b$ with $a,b\in\ZZ$, $b\ne0$. By Fact~\ref{fact:den} and Lemma~\ref{lem:content},
$A_n:=T_nx^{6n}Q_n(1/x)$ and $B_n:=T_nx^{6n}P_{3,n}(1/x)$ lie in $d_n\ZZ$ (both are integer combinations of
$x^{6n-2l}$, $l\le3n$, with coefficients in $d_n\ZZ$). So $N_n:=(aA_n-bB_n)/d_n\in\ZZ$, and by Lemma~\ref{lem:padic}
$N_n=b\,(T_n/d_n)\,x^{6n}E_n$ in $\QQ_p$. By Lemma~\ref{lem:nonvanishing}, $N_n\ne0$ for infinitely many $n$; for those
$n$, $|N_n|\cdot|N_n|_p\ge1$. On the other hand,
\[
|N_n|\le(|a|+|b|)\frac{T_n}{d_n}x^{6n}\max\bigl(|Q_n(1/x)|,|P_{3,n}(1/x)|\bigr),
\]
\[
|N_n|_p=|b|_p\,|T_n/d_n|_p\,x^{-6n}p^{-v_p(E_n)}\le x^{-6n}x^{-(2n+2)}(8n+2)^2,
\]
using $|b|_p\le1$, $d_n\mid T_n$ and Lemma~\ref{lem:padic}. The factors $x^{\pm6n}$ cancel:
\[
\begin{aligned}
0\le{}&\log(|a|+|b|)+\log\frac{T_n}{d_n}\\
&+\log\max\bigl(|Q_n(1/x)|,|P_{3,n}(1/x)|\bigr)-(2n+2)\log x+2\log(8n+2).
\end{aligned}
\]
Divide by $n$ and let $n\to\infty$ along these $n$. By the prime number theorem, $\frac1n\log T_n=\frac1n(\psi(4n)+
\psi(2n))\to6$. A prime $q\in\bigl(\frac n{t+1},\frac n{t+3/4}\bigr]$, $t\ge0$, has $\{n/q\}\ge\frac34$; these intervals
are disjoint, so for every $K$
\[
\liminf_n\frac1n\log d_n\ge\sum_{t=0}^K\Bigl(\frac1{t+3/4}-\frac1{t+1}\Bigr)
\]
by the prime number theorem at the $2(K+1)$ endpoints, and the right side tends to $\psi(1)-\psi(\frac34)=3\log2-\frac\pi2$
as $K\to\infty$ (here $\psi$ is the digamma function). By Lemma~\ref{lem:perron},
$\limsup\frac1n\log\max(|Q_n(1/x)|,|P_{3,n}(1/x)|)\le\log\rho(x^{-2})$. Hence $0\le M(x)$, a contradiction.
\end{proof}

\begin{certificate}\label{cert:rho}
$M(x)<0$ for every integer $x\ge79$, and $M(x)>0$ for every integer $2\le x\le78$.
\end{certificate}

\emph{Verification} (\file{cert\_rho.py}). For $2\le x\le199$ the integer polynomial $x^6\chi_{1/x^2}$ has its four roots
isolated in Arb balls \cite{Arb}; with $\rho^\pm$ the maximum over the roots of the upper (resp.\ lower) endpoint of
$|\lambda|$, one gets $M^+(x)<0$ for $79\le x\le199$ and $M^-(x)>0$ for $x\le78$. For $x\ge200$ put $W=x^{-2}\le
200^{-2}$; bounding each coefficient $a_i(W)$ of $\chi_W$ by $\sum_j|a_{i,j}|200^{-2j}$, where $a_i(W)=\sum_ja_{i,j}W^j$, one
checks $120^4>\sum_{i<4}|a_i(W)|120^i$ (the ratio is $0.651$), so all roots satisfy
$|\lambda|<120$ by Cauchy's bound, and $M(x)\le6-(3\log2-\frac\pi2)+\log120-2\log200<-0.31$. Selected values:

\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lccccc}
\toprule
$x$ & $79$ & $81$ & $83$ & $89$ & $97$\\
$M(x)$ & $-0.0259$ & $-0.0814$ & $-0.1356$ & $-0.2901$ & $-0.4800$\\
\midrule
$x$ & $121$ & $125$ & $128$ & $169$ & \\
$M(x)$ & $-0.9645$ & $-1.0354$ & $-1.0870$ & $-1.6885$ & \\
\bottomrule
\end{tabular}
\end{center}

The exact threshold, the root of $M$, is $x^*=78.0868$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $x=p^k\ge79$: $(8w+1)(9w-1)(25w-16)\ne0$ at $w=x^{-2}$, Lemma~\ref{lem:nonvanishing} applies, and $M(x)<0$ by
Certificate~\ref{cert:rho}. Apply Proposition~\ref{prop:budget}.
\end{proof}

\begin{remark}[without the content lemma]\label{rem:nocontent}
Without Lemma~\ref{lem:content} one takes $d_n=1$, and the constant $6-(3\log2-\frac\pi2)$ becomes $6$. The same
script certifies the resulting budget $M_0(x)=6+\log\rho(x^{-2})-2\log x$ to be negative for $99\le x\le399$ (Arb) and,
by the same Cauchy bound, $M_0(x)\le6+\log120-2\log400<-1.19$ for $x\ge400$; and $M_0(x)>0$ for $x\le98$. So this weaker
argument gives $\theta_p(x)\notin\QQ$ for $x\ge99$ (the threshold is $98.27$).
\end{remark}

\section{Remarks}\label{sec:remarks}

\begin{remark}[the growth constant]\label{rem:growth}
At $w=0$ the quartic is $\chi_0(\lambda)=(\lambda-16)^4$, and $\partial_w\chi_w(16)|_{w=0}=2^{26}$. Hence for small $w$ the
roots are $\lambda\approx16+2^{13/2}w^{1/4}e^{i\pi/4}i^j$, and $\rho(x^{-2})$ is substantially larger than $16$ for the
$x$ of interest ($\rho\approx24.93$ at $x=81$). Replacing $\rho$ by $16$ would suggest the threshold $e^{4.13}\approx62.3$.
Lemma~\ref{lem:perron} is only an upper bound, but numerically the growth of $P_{3,n}(1/x)$ does approach $\rho$ (at
$x=64$ it is $3.16$ for $n=40$ and still rising towards $\log\rho=3.27$), so that value should not be attainable with
these forms; this is a numerical observation.
\end{remark}

\begin{remark}[smaller $x$: a numerical observation]\label{rem:wall}
The following is numerical and is not claimed as a theorem. Deforming the exponents of Lysov's Rodrigues formula,
\[
Q(t)=\mathfrak d^n\bigl[(t-1)^nt^n\,\mathfrak d^n[t^{\beta n}\mathfrak D^{\kappa n}[(t-1)^{\kappa n}t^{\gamma n}]]\bigr],
\]
written in $t=z^2$, with $\mathfrak d:t^m\mapsto2mt^{m-1}$, $\mathfrak D:t^m\mapsto(2m-1)t^{m-1}$ and $\beta n,\kappa n,\gamma
n\in\ZZ$, keeps the contact order $2n+1$ for $f_3$ when $\beta\ge1$, $\kappa\ge\beta+1$ and $\gamma\ge\kappa$. We have
only a proof sketch of this (the proof of \cite[Lemma~3.1]{Kri26} appears to go through), and it is confirmed
numerically. Lysov's forms are $(\beta,\kappa,\gamma)=(1,2,2)$. Scanning about $150$ members in exact arithmetic, the best
is $(1.5,2.5,3.5)$ (defined for even $n$). Its denominators are $\lcm(1,\dots,7n)\lcm(1,\dots,3n)$ (to within
$O(\log n)$ in the exponent, measured for $n\le100$), and the upper envelope of its archimedean growth, estimated for
$n\le400$, puts its threshold at $x^*\approx49.4$. It would add $64,67,71,73$ to Theorem~\ref{thm:main}. Measuring in nats per unit of excess contact for $f_3$ beyond the degree (that is, per $n$; for Lysov's forms this is
exactly $M(x)$), it misses $49$ by about $0.01$, $32$ by about $1.2$, and $27$ by about $1.7$. Further families tried (Hata's
forms \cite{Hat98}, four-layer Rodrigues formulas, random three-layer ones) did no better. Stacking the holonomy bound
of \cite{CDT} on top would require a rank that we could neither establish nor exclude. Asymptotic net exponents in
these units (negative is good; the first row is $M(x)$, the second numerical):
\begin{center}\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{lcccccc}
\toprule
$(\beta,\kappa,\gamma)$ & $x^*$ & $x=27$ & $32$ & $49$ & $64$ & $67$\\
\midrule
$(1,2,2)$ (Lysov) & $78.09$ & $+2.44$ & $+2.04$ & $+1.05$ & $+0.45$ & $+0.34$\\
$(1.5,2.5,3.5)$ & $49.4$ & $+1.67$ & $+1.17$ & $+0.01$ & $-0.52$ & $-0.61$\\
\bottomrule
\end{tabular}
\end{center}
\end{remark}

\section{What is computer-assisted}\label{sec:computer}

\begin{itemize}
\item Fact~\ref{fact:rec} is from \cite[Prop.~3.4]{Kri26}: exact creative-telescoping certificates and exact operator
algebra. The polynomials $p_i$ are shipped as \file{certificates/i1\_L4\_symbolic.json}.
\item Certificate~\ref{cert:p0} (\file{certificates/cert\_p0.py}): exact rational arithmetic and certified root
isolation.
\item Certificate~\ref{cert:rho} and Remark~\ref{rem:nocontent} (\file{certificates/cert\_rho.py}): Arb ball arithmetic
at $200$ bits with rigorous endpoints, and an exact Cauchy bound.
\item Sanity checks, not used in the proof: exact integer computation of $N_n$'s two factors, of
Lemma~\ref{lem:content} and of Fact~\ref{fact:contact} for $n=4,8,\dots,64$ at $x=64,79,81$ (\file{scripts/exact\_budget.py});
Lemma~\ref{lem:content} for every $n\le300$ (\file{content\_check.py} of our earlier pilot, not included).
\end{itemize}
The certificate scripts use python-flint \cite{pyflint,FLINT} and run in about a second each. The folders
\file{certificates/} and \file{scripts/} are in the repository \repourl{}, tag \texttt{v1}.

\section{Provenance and use of AI tools}\label{sec:provenance}

\subsection*{Provenance}
The $p$-adic reading of Lysov's forms was suggested by a survey of which general irrationality criteria still had
untried targets; that survey's threshold ($62.3$) used the value $16$ for the growth constant and is corrected by
Remark~\ref{rem:growth}. The external inputs are the prime number theorem and the results of \cite[\S3]{Kri26}, which in
turn use Lysov's explicit formula \cite{Lys18}; \cite{Kaw26} is used only for comparison.

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to
search the literature, to develop the proofs, to write the scripts and produce the certificates, to referee the
arguments, and to draft this text. The referee reports were also produced by Claude models, working adversarially on
separate copies of the files; they are not a substitute for a human expert's reading. The author directed the project
and is responsible for its content. None of the results is verified in a proof assistant.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}